\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,textwidth=159mm,textheight=244mm,top=26mm,
            headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathpazo}
\usepackage{tgpagella}
\usepackage{microtype}
\usepackage{enumitem,fancyhdr,titlesec,xcolor}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\input{glyphtounicode}
\newcommand{\mapdelimiters}[1]{%
  \pdfglyphtounicode{parenleft#1}{0028}\pdfglyphtounicode{parenright#1}{0029}%
  \pdfglyphtounicode{bracketleft#1}{005B}\pdfglyphtounicode{bracketright#1}{005D}%
  \pdfglyphtounicode{braceleft#1}{007B}\pdfglyphtounicode{braceright#1}{007D}%
  \pdfglyphtounicode{floorleft#1}{230A}\pdfglyphtounicode{floorright#1}{230B}%
  \pdfglyphtounicode{radical#1}{221A}}
\mapdelimiters{big}\mapdelimiters{Big}\mapdelimiters{bigg}\mapdelimiters{Bigg}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\definecolor{ink}{HTML}{163C55}
\definecolor{link}{HTML}{105376}
\definecolor{citelink}{HTML}{0A625D}
\newcommand{\papertitle}{Exponential strong converses at mismatch capacity for full-support and binary-input channels}
\newcommand{\byline}{Mark Gladden - Astra 6.3}
\newcommand{\affiliation}{EQP.ai research laboratory}
\newcommand{\keywords}{mismatched decoding, exponential strong converse, mismatch capacity, generalized mutual information, channel mixtures, binary-input channels, erasures}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=citelink,
  pdftitle={\papertitle},pdfauthor={\byline},pdfkeywords={\keywords},
  pdfsubject={Coding theorems and mismatched decoding, \affiliation},
  pdfdisplaydoctitle=true}
\title{\papertitle}
\author{\byline\\\affiliation}
\date{}
\titleformat{\section}{\color{ink}\large\bfseries}{\thesection}{0.75em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\thesubsection}{0.75em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .7ex minus .3ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .5ex minus .2ex}{.55ex}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt,label=(\roman*)}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\cC}{\mathcal C}
\newcommand{\E}{\mathbb E}
\newcommand{\p}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\imath}
\newcommand{\given}{\mid}
\newcommand{\wrt}{\Vert}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tit}{\emph{IEEE Trans.\ Inform.\ Theory}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{\papertitle}{title}
\begin{center}
  {\fontsize{18}{22}\selectfont\bfseries\color{ink}
  Exponential strong converses at mismatch capacity\\
  for full-support and binary-input channels\par}
  \vspace{8pt}
  {\large \byline\par}
  \vspace{2pt}
  \affiliation
\end{center}
\begin{list}{}{\setlength{\leftmargin}{1.35em}\setlength{\rightmargin}{1.35em}}
\item[]\small
\textbf{Abstract.} \hyphenpenalty=10000
We prove that the average probability of correct decoding decays exponentially at every fixed rate above the operational mismatch capacity for three classes of finite discrete memoryless channels. The result covers full-support channels with any finite nonnegative product metric, binary-input channels with a positive metric, and channels with a positive metric admitting a supported strict drift certificate. Ties count as errors or are broken uniformly. For positive metrics in these classes the capacity equals the regularized generalized mutual information. We weight words by their individual success probabilities and bound the tilted sum of rival scores by conditioning on outputs of a nearby channel. A fixed probability of resampling restores the exact channel under test. A mixture inequality controls the change in rate and gives a continuity criterion for the capacity formula at sparse channels. At full support, metric zeros restrict capacity to the inputs with positive scores at every output. We also show that growing tilts can invalidate a proposed expectation bound even along codes approaching capacity.


\end{list}

\section{The rate above which success is exponentially small}

Suppose a code of length $n$ is decoded correctly with probability
$\exp(-\sqrt n)$. Can its rate stay a fixed amount above the highest
rate achievable with vanishing error under the same decoding metric?
A formula for the reliable rate alone gives no answer. Even a proof
that the error tends to one would allow this example.

Csiszár and Narayan \cite[Problem~4, p.~41]{CN} asked for a strong
converse for a prescribed decoding metric. Scarlett et al.\
\cite[Open Problem~13]{survey} also asked for the speed of convergence,
for both average and maximal error. On the classes in
Theorem~\ref{thm:main}, we show that the success probability in the
example is too large. At each fixed rate above the operational capacity,
\emph{every} sufficiently long code has exponentially small average
success. Maximal error is at least average error, so its convergence
to one follows with the same bound.

The main difficulty is to extract a rate constraint from very little
success. With positive scores we can use concentration to control how
far the transmitted word falls behind its strongest rival. This controls
one maximum. To count all the rivals, start at a nearby channel and
independently redraw each output with a small fixed probability.
Choose the starting channel so that the final output has exactly the
law under which success was measured. The redraw favors rivals that
differ from the transmitted word in many metric classes. This gives
a distance penalty in the bound on their initial scores. Weighting words by their individual
success probabilities lets us do this on the entire code, including
words whose scores coincide at every observation.

\subsection{Which threshold is at issue?}

For a fixed metric the mismatch capacity is the operational threshold
for vanishing error. The product-space lower bound applies the
constant-composition random-coding bound, often called the LM rate,
to blocks \cite[Proposition~1 and (17)]{CN}. In the same paper,
Problem~6 asks whether this lower bound gives capacity and Problem~5
concerns exponential decay of error \emph{below} capacity. These are
distinct from the question above capacity.

The converse of Asadi Kangarshahi and Guillén i Fàbregas
\cite[Theorem~1]{AG} bounds maximal error exponentially close to one
above a single-letter upper bound. Such a result also controls average
success at any fixed gap above that bound under the same decoding rule.
Indeed, if average success is $p>0$, at least $pM/2$ of the $M$ messages
have success at least $p/2$. Retain those messages. Either
$\log(2/p)/n$ exceeds half the gap, or the retained rate exceeds the
threshold by at least half the gap. In the latter case the bound on
the minimum success of the subcode bounds $p/2$ from above.
Somekh-Baruch \cite[Theorem~2]{SBmulti} gives an exponential converse
for average success using multicast transmission. These results give
the desired conclusion wherever the corresponding threshold is tight.
Section~\ref{sec:comparison} exhibits a rate strictly between capacity
and the particular multicast threshold.

With two inputs \emph{and} two outputs, see the dichotomy in
\cite[Example~6]{CN} and \cite[Example~1]{AG}. With three outputs, an achievable rate can exceed the
one-letter LM rate \cite[(9)--(11)]{SSMG}. See
\cite[Sec.~2.2 and Appendix~A]{Scarlett} for a correction that
preserves this separation. Our binary result allows any finite
output alphabet.

\subsection{Relation to the multiletter formula}

Somekh-Baruch \cite[Theorem~1 and (33)--(35)]{SBmargin} identifies the
regularized LM rate for bounded additive scores with the regularized
generalized mutual information (GMI) and with the best reliable rate
over fixed positive decoding margins per symbol. We prove the identity
of the two coding bounds that we use. Section~\ref{sec:tilts} discusses
the distinction between such identities and proposed general capacity
formulas in \cite{SBgeneral,MMG}.

Mergen \cite{Mergen} announces the multiletter LM equality for the
positive-metric classes considered here. We credit that work for the
drift condition, the full-support and binary constructions, and the
idea of forming a competitor before resampling. The reported argument
starts at the given channel and redraws with probability of order
$n^{-1/2}$. It concerns reliable codes. At that scale the expected
gain even for disagreements proportional to $n$ is only of order
$\sqrt n$. The concentration estimate below allows an advantage of
order $\sqrt{n\log(1/p)}$ at success $p$. For $p=e^{-cn}$ this can be
linear in $n$. Redrawing \emph{into} the given channel at a fixed
probability provides linear drift. A separate bound on channel mixtures
makes the resulting change of rate arbitrarily small. We obtain the
weak formula as a consequence and assume no general capacity identity.

\section{Model and results}\label{sec:model}

Let $\X,\Y$ be nonempty finite sets. Write $W_a=W(\cdot\given a)$
for the rows of a discrete memoryless channel (DMC), and $W^n$ for
its product. Logarithms are natural and $L=\log|\X|$. For a fixed
finite $q:\X\times\Y\to[0,\infty)$ define
\[
 q^n(x,y)=\prod_{i=1}^n q(x_i,y_i),\qquad x\in\X^n,\quad y\in\Y^n .
\]
A code $\cC\subseteq\X^n$ has $M\ge1$ distinct equiprobable words.
The receiver maximizes $q^n$ over the code. A top tie is an error
under the \emph{strict} rule. The \emph{uniform} rule draws uniformly
among all maximizers, even when every score is zero. Let $p$ denote
average success including decoder randomness. Deleting competitors
cannot decrease success for a retained word at any observation.

The operational mismatch capacity $C(W,q)$, or $C(W)$ for fixed $q$,
is the supremum of $r\ge0$ attainable at all sufficiently large $n$
with $\log M\ge nr$ and vanishing average strict error. Taking smaller
rates gives the same supremum under a limit inferior rate convention.
A tied true maximizer has uniform error at least $1/2$, so strict error
lies between uniform error and twice that error. Thus the capacities
agree. Discarding messages above twice the average error retains at
least half the code, giving the same capacity for maximal error.
In the distance convention of \cite[Sec.~II]{CN}, minimize sums of
$-\log q$ shifted to be nonnegative, with $-\log 0=+\infty$. For $q\equiv0$ all words tie and no shift is needed.

\subsection{Positive scores and drift}

For $q>0$ on \emph{all} pairs, put $g_a(y)=\log q(a,y)$ and write
$a\sim b$ when $g_b-g_a$ is constant on $\Y$. Let $K$ be the number
of classes. The equivalence uses the entire output alphabet even
if $W$ has zeros. A \emph{supported strict drift certificate}
consists of a DMC $V$, a function $h:\X\to\mathbb R$ and $\gamma>0$
such that, for all $a,b\in\X$,
\begin{align}
 \supp V_a &\subseteq \supp W_a, \label{eq:support}\\
 \E_{V_a}[g_b-g_a]&\ge h(b)-h(a)+\gamma\ind_{\{a\not\sim b\}}.
 \label{eq:drift}
\end{align}
Words with the same counts of each letter have the same \emph{type}.
The potential cancels between words of a common type. On a general
code it will enter as an input offset in a coding bound.

For an arbitrary law $P$ on $\X^m$ and finite $s\ge0$, define
\begin{align}
 \ii_{P,s}^{(m)}(x,y)
   &=\log\frac{q^m(x,y)^s}{\sum_{z\in\X^m}P(z)q^m(z,y)^s},\label{eq:density}\\
 G(W)&=\sup_{m\ge1}\ \sup_{P,\,0\le s<\infty}
       \frac1m\E_{P W^m}\ii_{P,s}^{(m)}(X,Y).\label{eq:G}
\end{align}
Here $m$ is an integer. The tilt $s$ may depend on the block and
prior. No optimizer is required. For $P(x)>0$, the density is at most
$-\log P(x)$, so $0\le G(W)\le L$ by $s=0$ and the entropy bound.

\begin{theorem}[Exponential strong converse]\label{thm:main}
For each of the following channel and metric pairs and each
$R>C(W,q)$ there are constants $c>0$ and $n_0$ such that for every
$n\ge n_0$ and every code of size $M\ge e^{nR}$,
\begin{equation}
  p\le e^{-cn}\qquad\text{under either the strict or the uniform rule}.
  \label{eq:exp}
\end{equation}
\begin{enumerate}
\item $W$ has full support, meaning $W(y\given a)>0$ for all $a,y$,
and $q$ is any finite nonnegative metric.
\item $|\X|=2$ and $q>0$, with arbitrary row supports.
\item $q>0$ and \eqref{eq:support}--\eqref{eq:drift} hold.
\end{enumerate}
In every positive-metric case above, $C(W)=G(W)$. In case~(i) put
\[
 S=\{a\in\X:q(a,y)>0\ \text{for every }y\in\Y\}.
\]
Then $C(W,q)=C_S$, where $C_S$ is the mismatch capacity with the
inputs restricted to $S$, defined as zero for $S=\varnothing$.
For nonempty $S$ this capacity is given by \eqref{eq:G} on the
restricted alphabet.
\end{theorem}

Consequently any fixed allowed error strictly between zero and one
gives the same first-order capacity in these cases. Indeed reliable
codes suffice below capacity, while at any fixed rate excess
\eqref{eq:exp} forces the error to one even along a subsequence.
The bound averages over the messages. It allows some individual words
to be reliable. Arbitrary deterministic tie rules would change the
problem. With a constant score, for instance, a rule allowed to use
the received word could implement a different decoder.

\begin{theorem}[Channel mixtures]\label{thm:mix}
Fix $q>0$. For $F=C$ and for $F=G$, all DMCs $W,U$ on the same
alphabets and $0\le t\le1$ satisfy
\begin{equation}
 F((1-t)W+tU)\le(1-t)F(W)+tL .\label{eq:mix}
\end{equation}
Both functionals are upper semicontinuous on the closed channel
polytope and locally Lipschitz within the relative interior of each
fixed support face. The function $G$ is continuous everywhere. The
function $C$ is continuous at every $W$ with $C(W)=G(W)$, even
along changes of support.
\end{theorem}

Theorem~\ref{thm:mix} is proved independently of
Theorem~\ref{thm:main}. Its upper bound for $G$ will suffice for the
converse. Its operational version also applies at positive-metric
channels where we have no equality proof.

\section{Coding bounds and channel mixtures}\label{sec:mix}

\subsection{A finite block suffices for achievability}

\begin{lemma}\label{lem:achieve}
For every $W$ and positive $q$, $G(W)\le C(W)$.
\end{lemma}
\begin{proof}
We recall the random-coding argument for the GMI
\cite[Sec.~II, (12)]{GLT}. Fix $m,P,s$ in \eqref{eq:G}. A nonpositive mean
block density gives a trivial bound since $C(W)\ge0$, so assume a positive mean. Draw $M$
words independently, each consisting of $k$ independent blocks with
law $P$. Given a transmitted word and its output, a random rival
achieves at least the true score with probability at most
$\exp(-\sum_{j=1}^k\ii_{P,s}^{(m)}(X_j,Y_j))$ by Markov's inequality
on the $s$th power of the score ratio. The bound is trivial at $s=0$.
For $\eta>0$ the ensemble average strict error is therefore at most
\[
 \p\left\{\sum_{j=1}^k\ii_{P,s}^{(m)}(X_j,Y_j)
                     <\log M+k\eta\right\}+e^{-k\eta}
\]
by the union bound on the complementary event. If $\log M/k$ tends
to a number below the mean block density, choose $\eta$ smaller than
the gap. The densities are independent, identically distributed and bounded
for these fixed parameters. Chebyshev's inequality gives convergence
to zero.

Some realization has at most this average error. Every message sharing
its word with another has strict error one. Discarding all such
messages leaves a fraction $1-o(1)$ and vanishing average error.
For any target length $n$, use $k=\lfloor n/m\rfloor$ and append the
same $n-km$ letters to each word. Their common score factor is positive
for every output, preserving decisions. Taking all smaller rates per
symbol proves the claim.
\end{proof}

We will need the freedom to insert a real offset $a(x)$ for each
word in the \emph{bound}, leaving the decoder unchanged. The dual LM
expression \cite[(15)]{SBmargin} uses
\begin{equation}
 \ii_{P,s,a}^{(m)}(x,y)=
 \log\frac{q^m(x,y)^s e^{a(x)}}
               {\sum_{z\in\X^m}P(z)q^m(z,y)^s e^{a(z)}} .
 \label{eq:offset}
\end{equation}
Adding a common constant to all offsets has no effect. A tilt of $ms$ on the mean log score gives our tilt $s$
on the sum. We verify the identity in \cite[(33)--(35)]{SBmargin}.

\begin{lemma}[Removing input offsets]\label{lem:LM}
Adding the supremum over $a$ in this dual expression leaves
\eqref{eq:G} unchanged. For either expression the supremum over
block lengths equals the limit of the optimized normalized values.
\end{lemma}
\begin{proof}
Repeat $m,P,s,a$ independently $k$ times and let $J$ be the type
of the $k$ input blocks, treating each block as a letter. Given
$J=j$ of probability $w_j>0$, the conditional prior is $P_j$.
In the product of the $k$ denominators restrict the sum to words
of type $j$. Their total offset equals the transmitted offset,
so pointwise on $J=j$,
\[
 \sum_{\ell=1}^k \ii_{P,s,a}^{(m)}(X_\ell,Y_\ell)
    \le -\log w_j+\ii_{P_j,s}^{(km)}(X^k,Y^k),
\]
where $X^k,Y^k$ denote the concatenations. Taking expectations gives
$k\E\ii_{P,s,a}^{(m)}\le H(J)+kmG(W)$. Since
$H(J)\le|\X|^m\log(k+1)$, division by $km$ and passage to the
limit give the upper bound. Taking $a=0$ gives the reverse bound.
Finally a fixed block can be repeated with additive offsets and the
same $s$, followed by deterministic padding of length less than $m$
with zero additional offset. The density adds over repetitions and
padding contributes zero. Thus the limit inferior of the optimized
normalized values is at least each fixed block value, as required.
\end{proof}

\subsection{Shortening codes}

We prove \eqref{eq:mix} for $C$. The endpoints follow from $C\le L$.
Fix $0<t<1$ and put $W_t=(1-t)W+tU$. If $C(W_t)\le tL$ there is
nothing to prove. Otherwise take $tL<r<C(W_t)$ and codes of size
$M_n\ge e^{nr}$ with strict error $\varepsilon_n\to0$. Generate
$W_t^n$ by including each coordinate in a random set $B$ independently
with probability $t$, independently of the message. Use $U$ on $B$
and $W$ on $A=[n]\setminus B$, where $[n]=\{1,\ldots,n\}$.

With probability $1-o(1)$, $\big||B|-tn\big|\le n^{2/3}$ by
Chebyshev's inequality. The conditional average error, averaged
over $B$, is $\varepsilon_n$. Hence one such set has conditional
average error $\delta_n\le\varepsilon_n/(1-o(1))$. Fix it. Keep
the messages of conditional individual error at most $\sqrt{\delta_n}$,
keeping all if $\delta_n=0$. At least a fraction $1-\sqrt{\delta_n}$
remain. Partition them by their letters on $B$ and take a largest
part. Its size $N_n$ satisfies
\[
 \log N_n\ge \log M_n-|B|L+\log(1-\sqrt{\delta_n})
             \ge n(r-tL)-o(n).
\]
Deleting $B$ leaves distinct words and cancels a common positive
score factor. On this subcode decisions depend only on the remaining
outputs, whose conditional channel is $W^{|A|}$. The individual errors
are at most $\sqrt{\delta_n}$. The choice of $B$ requires no extra
observation at the receiver. For a related projection count in
zero-undetected-error coding see \cite[(50)--(52)]{BLS}.

For every sufficiently large target length $m$, choose the parent
length
\[
 n=\left\lfloor\frac{m-m^{3/4}}{1-t}\right\rfloor .
\]
Then $|A|=(1-t)n+O(n^{2/3})\le m$ eventually since $t$ is fixed,
and $|A|/m\to1$. Common padding to length $m$ gives
$C(W)\ge(r-tL)/(1-t)$. Letting $r$ increase to $C(W_t)$ proves
the operational inequality. The same shortening preserves total
log-score gaps, so a required gap $n\delta$ becomes at least
$m\delta/2$ for large $m$. Thus the margin characterization in
\cite[Theorem~1]{SBmargin} also suggests the optimized inequality for
$G$. We give a direct proof that works before optimization.

\subsection{Conditioning the prior}

For \eqref{eq:mix} with $F=G$, take any length $n$, prior $P$ and
finite $s\ge0$. Use the same random set $B$. For a fixed realization,
write $P_B$ for the marginal on $B$ and $P_{A\mid x_B}$ for the
conditional prior given $X_B=x_B$. For $P(x)>0$, restricting the
denominator of \eqref{eq:density} to $z_B=x_B$ gives the lower bound
\[
 P_B(x_B)\,q^{B}(x_B,y_B)^s
       \sum_{z_A}P_{A\mid x_B}(z_A)q^{A}(z_A,y_A)^s,
\]
where superscripts by a set indicate products over that set.
Cancelling the common positive factor yields
\begin{equation}
 \ii_{P,s}^{(n)}(x,y)\le -\log P_B(x_B)
           +\ii_{P_{A\mid x_B},s}^{(|A|)}(x_A,y_A).\label{eq:den}
\end{equation}
Given $B$ and $X_B=x_B$, the remaining pair has law
$P_{A\mid x_B} W^{|A|}$, with no independence assumption on the
input coordinates. The second term thus has conditional mean at most
$|A|G(W)$. The first averages, given $B$, to at most $|B|L$ by the
entropy bound. An empty block has one possible word and zero density
and entropy. Averaging over $B$ proves
\[
 \E_{P W_t^n}\ii_{P,s}^{(n)}
       \le n\big((1-t)G(W)+tL\big).
\]
This holds before optimizing any of $n,P,s$.

\subsection{One-sided control at a support boundary}

Write $m_W$ for the smallest positive entry of $W$ and put
\[
 \beta(W,T)=\max_{a,y:\,W(y\mid a)>0}
    \frac{(W(y\mid a)-T(y\mid a))_+}{W(y\mid a)}
 \le \frac{\|W-T\|_\infty}{m_W},
\]
where the norm is the largest absolute entry. Then $0\le\beta\le1$
and $T\ge(1-\beta)W$ entrywise. If $\beta>0$, the difference divided
by $\beta$ is a channel. If $\beta=0$, row sums force $T=W$.
Consequently for either functional,
\begin{equation}
 F(T)-F(W)\le\beta(W,T)\big(L-F(W)\big).\label{eq:beta}
\end{equation}
This proves upper semicontinuity. In the relative interior of a fixed
support face the positive entries are locally bounded below by some
$\mu>0$. Comparing any two channels there in both directions gives
a local Lipschitz constant $L/\mu$.

Each fixed $m,P,s$ term in \eqref{eq:G} is continuous in $W$ by a
finite sum, so $G$ is also lower semicontinuous. For comparison,
\cite[Lemma~2.5]{survey} treats continuity of the one-letter coding
bounds. The uniform estimate \eqref{eq:den} controls the supremum
over all block lengths from above. At $C(W)=G(W)$,
Lemma~\ref{lem:achieve} gives
$\liminf_{T\to W} C(T)\ge G(W)=C(W)$, completing the proof of
Theorem~\ref{thm:mix}. Section~\ref{sec:criterion} gives a converse to this
last continuity statement.

\section{From small success to a rate bound}\label{sec:transfer}

We keep $q>0$ throughout this section. Put
$B_0=\max\{1,\max_{a,b,y}|g_b(y)-g_a(y)|\}$. We first record the
bounded differences estimate of McDiarmid \cite{McD} in the
form needed here.

\begin{lemma}[Bounded differences]\label{lem:bd}
If $F$ is a real function of independent finite-valued variables and
changing coordinate $i$ changes it by at most $d_i$, each tail at
distance $u>0$ from its mean is bounded by
$\exp(-2u^2/\sum_i d_i^2)$. If all $d_i$ vanish the tails are zero.
\end{lemma}
\begin{proof}
For a centered variable in an interval of length $d$, the second
derivative of its log moment generating function is a variance
under exponential tilting. This is at most $d^2/4$ by comparison
with the squared distance to the interval midpoint. Integrating
twice gives the bound $\lambda^2d^2/8$ for the log moment generating
function. Reveal the coordinates in order. The successive increments
of the conditional expectation of $F$ are centered given the past
and have conditional range length at most $d_i$, by averaging the
same remaining coordinates for any two values of coordinate $i$.
Iteration gives the bound $\lambda^2\sum_i d_i^2/8$ for $F-\E F$.
Apply the exponential Markov inequality with
$\lambda=4u/\sum_i d_i^2$ to both signs.
\end{proof}

\subsection{A bound for the entire code}

Let $\ell(x)$ denote the string of metric classes in $x$, and let
$d(x,z)$ count the positions where $\ell(x)$ and $\ell(z)$ differ.
Write $p_x$ for success given $x$ on $W$, so $Mp=\sum_{x\in\cC}p_x$.

\begin{proposition}[Two-channel estimate]\label{prop:transfer}
Suppose \eqref{eq:drift} holds and
\begin{equation}
 W=(1-t)T+tV,\qquad 0<t<1,\label{eq:couple}
\end{equation}
with $T$ a channel. For every length-$n$ code with $p>0$ on $W$
under either rule, let $\eta=n^{-1}\log(1/p)$. For every finite $s\ge0$,
\begin{equation}
 \frac{\log M}{n}
 \le G(T)+\eta+\frac{s B_0\sqrt{2\eta}}{1-t}
       +\log\left(1+(K-1)e^{-st\gamma/(1-t)}\right).
 \label{eq:finite}
\end{equation}
In particular, at each $R>G(T)$ there is $c>0$ such that $p\le e^{-cn}$
on $W$ at \emph{every} length for which $\log M\ge nR$.
\end{proposition}

\begin{proof}
\emph{Success within a class string.}
Fix a string $l$. All words with $\ell(x)=l$ have log scores equal
to a common function of the output plus word-dependent constants,
by the definition of $\sim$. Only words with the largest constant
can win. If $j$ share that constant, their scores coincide everywhere,
so each has conditional success at most $1/j$ at every observation.
This argument permits different physical output laws for those words.
It gives
\begin{equation}
 \sum_{x:\ell(x)=l}p_x\le1 .
 \label{eq:mass}
\end{equation}
In particular $p\le1/M$ when $K=1$.

For the analysis choose the prior $P(x)=p_x/(Mp)$ on $\cC$, zero
elsewhere. Draw \emph{fresh} outputs given this input. Only the prior
has changed. We will use
\begin{equation}
 P\{\ell(X)=l\}\le\frac1{Mp},\qquad
 \E_P\log\frac1{p_X}=\log\frac1p-D(P\wrt U_{\cC})\le n\eta,
 \label{eq:weight}
\end{equation}
where $U_{\cC}$ is uniform on $\cC$ and $D(P\wrt Q)=
\sum_{x:P(x)>0}P(x)\log(P(x)/Q(x))$ is relative entropy.
The identity follows by substitution and nonnegativity follows from
$\log u\le u-1$.

\emph{The largest advantage.}
For $x,z\in\cC$ and $y\in\Y^n$ define
\begin{equation}
 D_{x,z}(y)=\sum_{i=1}^n\big(g_{z_i}(y_i)-g_{x_i}(y_i)\big),
 \qquad F_x(y)=\max_{z\in\cC}D_{x,z}(y).
 \label{eq:F}
\end{equation}
The term $z=x$ makes $F_x\ge0$. Success requires $F_x=0$.
A change in one coordinate changes each difference and hence the
maximum by at most $2B_0$. Put $\mu_x=\E_{W^n(\cdot\mid x)}F_x$.
For $p_x>0$, the lower tail in Lemma~\ref{lem:bd} gives
\[
 p_x\le\p_{W^n(\cdot\mid x)}\{F_x=0\}
     \le e^{-\mu_x^2/(2nB_0^2)},\qquad
 \mu_x\le B_0\sqrt{2n\log(1/p_x)} ,
\]
also valid when $\mu_x=0$. By concavity of the square root and
\eqref{eq:weight},
\begin{equation}
 \E_P\mu_X\le n B_0\sqrt{2\eta}.
 \label{eq:mean}
\end{equation}

\emph{The direction of resampling.}
Given $x$, draw $Y'\sim T^n(\cdot\mid x)$. Independently at each
coordinate keep $Y'_i$ with probability $1-t$ and otherwise draw a
fresh output from $V_{x_i}$. The resulting $Y$ has law
$W^n(\cdot\mid x)$ by \eqref{eq:couple}. Set
\[
 H_x(y')=\E[F_x(Y)\mid x,Y'=y'],\qquad h_n(x)=\sum_i h(x_i),
\]
where the replacement rule defines $H_x$ on all $y'$. For every $z$
we have
\begin{align}
 H_x(y') &\ge \E[D_{x,z}(Y)\mid x,Y'=y']\notag\\
 &= (1-t)D_{x,z}(y')+t\sum_i\E_{V_{x_i}}[g_{z_i}-g_{x_i}]\notag\\
 &\ge (1-t)D_{x,z}(y')+
            t\big(h_n(z)-h_n(x)+\gamma d(x,z)\big).
 \label{eq:conditional}
\end{align}
The same conditional expected maximum dominates every conditional
mean. Thus one may choose a rival after seeing $y'$ and before the
redraws. Also $\E[H_x(Y')\mid x]=\mu_x$.

\emph{Summing over all rivals.}
Use the offset and distance parameter
\[
 a(z)=\frac{st}{1-t}h_n(z),\qquad \theta=\frac{st\gamma}{1-t}.
\]
Move the potential in \eqref{eq:conditional} to the side with the
initial score. For $x$ with $P(x)>0$, the reciprocal of the ratio
inside the logarithm in \eqref{eq:offset} satisfies
\begin{align}
 \exp\{-\ii_{P,s,a}^{(n)}(x,y')\}
 &=\sum_{z\in\cC}P(z)\exp\{s D_{x,z}(y')+a(z)-a(x)\}\notag\\
 &\le \exp\left\{\frac{sH_x(y')}{1-t}\right\}
                  \sum_{z\in\cC}P(z)e^{-\theta d(x,z)}\notag\\
 &\le \frac{\exp\{sH_x(y')/(1-t)\}}{Mp}
           \big(1+(K-1)e^{-\theta}\big)^n .
 \label{eq:sum}
\end{align}
For the last line group by class string and use \eqref{eq:weight}.
In summing over all strings, each coordinate gives one agreeing
choice and $K-1$ other choices. Taking logs \emph{before} averaging
and then applying \eqref{eq:mean} gives
\[
 \frac1n\E_{P T^n}\ii_{P,s,a}^{(n)}
 \ge \frac{\log(Mp)}n-\frac{sB_0\sqrt{2\eta}}{1-t}
                         -\log\big(1+(K-1)e^{-\theta}\big).
\]
Lemma~\ref{lem:LM} bounds the left side by $G(T)$. Rearranging
proves \eqref{eq:finite}.

For $R>G(T)$ take a finite $s$ so that
$\delta=R-G(T)-\log(1+(K-1)e^{-\theta})>0$. With
$A=sB_0\sqrt{2}/(1-t)$, any code at rate at least $R$ and with
positive success satisfies $\eta+A\sqrt\eta\ge\delta$. Thus one may
take
\begin{equation}
 c=\left(\frac{\sqrt{A^2+4\delta}-A}{2}\right)^2>0 .
 \label{eq:c}
\end{equation}
The conclusion includes $p=0$ automatically.
\end{proof}

\subsection{A margin interpretation}

The same coupling yields a more operational conclusion. It also
gives a second way to finish the proof without summing the weights
in \eqref{eq:sum}. Write
$H_2(u)=-u\log u-(1-u)\log(1-u)$ with $0\log0=0$.

\begin{corollary}\label{cor:margin}
Under the hypotheses of Proposition~\ref{prop:transfer}, suppose
$K\ge2$. For every $\varepsilon>0$ there exist $c,\kappa,b>0$
such that for all large $n$, every code of success $p\ge e^{-cn}$
on $W$ has a subcode of rate at least $\log M/n-\varepsilon$
satisfying, for each retained $x$,
\begin{equation}
 \p_{T^n(\cdot\mid x)}
 \{\text{some retained }z\ne x\text{ has }D_{x,z}(Y')\ge-\kappa n\}
 \le e^{-bn}.\label{eq:margin}
\end{equation}
\end{corollary}
\begin{proof}
Choose $0<\alpha<1-1/K$ with
$b_K(\alpha)=H_2(\alpha)+\alpha\log(K-1)<\varepsilon/2$.
Words with $p_x\ge p/2$ contribute at least $Mp/2$ to $\sum_x p_x$.
By \eqref{eq:mass} they occupy at least $Mp/2$ different class strings.
Take one such word per string and retain a largest type. There are
at most $(n+1)^{|\X|}$ types. Repeatedly keep one word and delete
all remaining words within class distance $<\alpha n$.
Each step removes at most $(n+1)e^{nb_K(\alpha)}$ words including
the chosen one. Indeed, for $j\le\alpha n$ use
$\binom nj\le e^{nH_2(j/n)}$ from the binomial law of parameter $j/n$
and monotonicity of $b_K$ up to $1-1/K$. The rate loss is at most
\[
 c+b_K(\alpha)+\frac{\log 2+(|\X|+1)\log(n+1)}{n},
\]
which is below $\varepsilon$ for sufficiently small $c$ and large $n$.

Use $H_x$ of the original code and set
$\kappa=t\gamma\alpha/(2(1-t))$. On the event in \eqref{eq:margin}
choose any witnessing rival as a function of $Y'$.
The common type cancels the potential in \eqref{eq:conditional}, giving
$H_x(Y')\ge t\gamma\alpha n/2$. Its mean is at most
$n B_0\sqrt{2(c+(\log 2)/n)}$, which is at most $t\gamma\alpha n/4$
after decreasing $c$ and increasing $n$. Changing one initial
coordinate changes $H_x$ by at most $2B_0$ by using the same
replacement randomness. Lemma~\ref{lem:bd} gives \eqref{eq:margin}
with $b=(t\gamma\alpha)^2/(32 B_0^2)$.
\end{proof}

The margin is on $T$, even though success was measured on $W$.
For a uniform prior on this subcode and fixed $s>(L+1)/\kappa$,
the logarithm of its sum of exponentials of $sD_{x,z}$ is at most
$\log(1+e^{-n})$ outside the event in \eqref{eq:margin} and at most
$n(L+sB_0)$ everywhere. Its expectation is $o(n)$. Thus $G(T)$
is at least the retained rate up to $o(1)$, giving the converse by
taking $\varepsilon<R-G(T)$.

\subsection{Choosing the starting channel}\label{sec:close}

Assume \eqref{eq:support}--\eqref{eq:drift}. Choose $t$ and define $T_t$ by
\[
 0<t<\min\left\{1,\min_{a,y:\,V(y\mid a)>0}
                          \frac{W(y\mid a)}{V(y\mid a)}\right\},
 \qquad T_t=\frac{W-tV}{1-t},
\]
where the interval is nonempty by support inclusion. Then $T_t$ is a DMC and $T_t\to W$ as
$t\downarrow0$. Fix $R>G(W)$. By \eqref{eq:beta} choose one such
$t$ with $G(T_t)<R$. Keep it fixed for all lengths.
Proposition~\ref{prop:transfer} proves \eqref{eq:exp} at $W$.
If $C(W)>G(W)$, an intervening rate would admit reliable codes
contradicting that estimate. Lemma~\ref{lem:achieve} now gives
$C(W)=G(W)$. This proves Theorem~\ref{thm:main}(iii).
One can also target $R>C(W)$ directly by using the operational
inequality \eqref{eq:beta} to get $G(T_t)\le C(T_t)<R$.

\section{Full support and finite nonnegative metrics}\label{sec:safe}

\subsection{Constructing the drift}

Suppose $W$ has full support and $q>0$. Center each log-score row by
\[
 \mu_a=\frac1{|\Y|}\sum_{y\in\Y}g_a(y),\qquad f_a=g_a-\mu_a .
\]
Take $\eta>0$ so small that
$V(y\mid a)=1/|\Y|-\eta f_a(y)>0$ for every $a,y$.
These are probability rows since $\sum_y f_a(y)=0$. With the
ordinary Euclidean norm over $\Y$, put
$h(a)=\mu_a-\eta\|f_a\|^2/2$. Directly,
\begin{align*}
 \E_{V_a}(g_b-g_a)
 &=\mu_b-\mu_a-\eta\langle f_a,f_b-f_a\rangle\\
 &=h(b)-h(a)+\tfrac{\eta}{2}\|f_b-f_a\|^2 .
\end{align*}
Equality of centered rows is exactly $a\sim b$. For $K\ge2$ take
$\gamma$ to be the smallest positive residual, which exists by
finiteness. For $K=1$ any $\gamma>0$ works. Full support supplies
\eqref{eq:support}, so case~(iii) applies.

\subsection{What continuity would imply at a sparse channel}\label{sec:criterion}

\begin{corollary}\label{cor:regular}
Fix $q>0$ and any full-support channel $U$. For every $W$,
\begin{equation}
 \lim_{\epsilon\downarrow0} C((1-\epsilon)W+\epsilon U)=G(W).
 \label{eq:path}
\end{equation}
Thus $C(W)=G(W)$ if and only if $C$ is continuous at $W$.
Lower semicontinuity along this one path already suffices.
\end{corollary}
\begin{proof}
Every channel on the path with $0<\epsilon\le1$ has full support,
so its capacity equals its regularized GMI by the construction above.
Continuity of $G$ gives \eqref{eq:path}. Lower semicontinuity along
the path gives $C(W)\le G(W)$, hence equality by
Lemma~\ref{lem:achieve}. Conversely, equality gives continuity by
Theorem~\ref{thm:mix}.
\end{proof}

The statement concerns thresholds. It gives no lower bound uniform in
$\epsilon$ on the exponent in \eqref{eq:c}. For example, the admissible
redraw probability may have to tend to zero when a transition used by
$V$ disappears.

\begin{example}[A sparse support]\label{ex:sparse}
On $\X=\Y=\mathbb Z/3\mathbb Z$, let $W_a$ give probabilities
$1-\delta,\delta$ to $a,a+1$ with $0<\delta<1/2$. Set
$g_a(a)=1$, $g_a(a+1)=-1$ and $g_a(a+2)=0$, and use $q=e^g$.
Taking $V_a$ concentrated on $a+1$ gives \eqref{eq:drift} with
$h=0,\gamma=1$. This example has positive capacity. For uniform
input the derivative at $s=0$ of the mean one-letter density is
$1-2\delta>0$, since the average of the three scores $g_a(y)$
is zero for each $y$. On the noiseless ternary channel
with $g_a(y)=\ind_{\{a=y\}}$, support forces $V_a$ to concentrate
on $a$. Adding the two drift inequalities for $a\ne b$ in opposite
orders would give $-2\ge2\gamma$. Thus support inclusion is a real
restriction on the construction.
\end{example}

\subsection{Reducing to safe inputs}

Now allow $q$ to vanish and keep $W$ of full support. Call the letters
in $S$ from Theorem~\ref{thm:main} \emph{safe}. Restricting codes
to $S$ gives $C(W,q)\ge C_S$, trivially also when $S$ is empty.
As observed for infinite distances in \cite[proof of Theorem~2,
p.~39]{CN}, a sufficiently small individual strict error already
forces finiteness of the transmitted distance almost surely for
a code with at least two words. For an exponential converse we must
also handle words that are seldom decoded correctly.

If $|\Y|=1$ the output is constant, so average success is at most
$1/M$ even on the restriction, and the assertion follows.
Otherwise let $w_*=\min_{a,y}W(y\mid a)>0$ and
$\lambda=-\log(1-w_*)>0$. For $x\in\cC$ write
$B(x)=\{i:x_i\notin S\}$. By independence, since each such
coordinate has a forbidden output of probability at least $w_*$,
\begin{equation}
 \p\{q^n(x,Y)>0\mid x\}\le e^{-\lambda|B(x)|}.
 \label{eq:unsafe}
\end{equation}
On a zero true product, success requires every product to be zero.
The conditional success probability there is at most $1/M$ under
either rule, including $M=1$.

Fix $R>C_S$, take $R_0=(R+C_S)/2$ and choose $0<\alpha<1/2$ so that
$a_\alpha=H_2(\alpha)+\alpha L<R-R_0$. For $M\ge e^{nR}$ we bound
the contribution to average success from positive true products.
Words with $|B(x)|>\alpha n$ contribute at most $e^{-\lambda\alpha n}$
by \eqref{eq:unsafe}. Partition the remaining words by the exact set
$B=B(x)$ and the exact symbols $x_B$. Fixing and deleting infrequent
letters also occurs in \cite[Lemma~5, (106)--(115)]{AG}. Here the
partition controls the sum of the success probabilities. There are at most
\[
 \sum_{j\le\alpha n}\binom nj |\X|^j\le(n+1)e^{na_\alpha}
\]
parts by the binomial bound used in Corollary~\ref{cor:margin}.
Parts of size below $e^{nR_0}$ have total mass at most
$(n+1)e^{-n(R-R_0-a_\alpha)}$.

In a larger part, delete the common coordinates $B$. This leaves
distinct safe words of length $m=n-|B|\ge(1-\alpha)n$ and rate
at least $R_0$. If $|S|\le1$ no such part exists. Otherwise the
positive-metric result on $S$ supplies an exponent $k>0$ at $R_0$.
To justify its use, write $w(x,y)$ for the original decoder's
probability of selecting $x$ and $w_A(x_A,y_A)$ for the shortened
part's probability, with $A=[n]\setminus B$. Pointwise,
\[
 \ind_{\{q^n(x,y)>0\}}\, w(x,y)\le w_A(x_A,y_A).
\]
On the indicated event the common factor on $B$ cancels after
restriction. Elsewhere the left side vanishes. Integration leaves
the unconditioned $W^m$ marginal on $A$, giving at most $e^{-km}$
on average in this part. Summing with the original weights gives,
for large $n$,
\begin{equation}
 p\le M^{-1}+e^{-\lambda\alpha n}
      +(n+1)e^{-n(R-R_0-a_\alpha)}+e^{-k(1-\alpha)n},
 \label{eq:safe}
\end{equation}
omitting the last term for $|S|\le1$. Taking $c$ below the minimum
of the positive decay rates absorbs the prefactors. Thus
\eqref{eq:exp} holds and $C(W,q)\le C_S$, proving case~(i).
 The argument uses full support
both to obtain \eqref{eq:unsafe} and to apply the result on $S$.
A sparse counterexample to this reduction is the noiseless binary
channel with $q(a,y)=\ind_{\{a=y\}}$. Its safe set is empty, yet
all $2^n$ words are decoded without error.

\section{Binary inputs with arbitrary supports}\label{sec:binary}

Suppose $\X=\{0,1\}$ and $q>0$. Put
\[
 d_*(y)=g_1(y)-g_0(y),\qquad
 u=\max_{y\in\supp W_0}d_*(y),\qquad
 v=\min_{y\in\supp W_1}d_*(y).
\]
If $d_*$ is constant then $K=1$ and the bound on class mass in
\eqref{eq:mass} gives the converse at $C=G=0$.
Assume henceforth $d_*$ is nonconstant.

If $u>v$, let $V_0,V_1$ be point masses at respective attaining
outputs. Set $h(0)=0$, $h(1)=(u+v)/2$ and $\gamma=(u-v)/2$.
The ordered comparisons are $u=h(1)-h(0)+\gamma$ and
$-v=h(0)-h(1)+\gamma$, giving case~(iii).

If $u<v$, any distinct words $x,z$ of the same type have the same
positive number $j$ of $0$ to $1$ and $1$ to $0$ changes. Thus for
every possible output under $x$, $D_{x,z}\le j(u-v)<0$.
All words having $\lfloor n/2\rfloor$ ones form a zero-error code of
size at least $2^n/(n+1)$ since this is a largest type.
Consequently $C(W)=\log 2$ and no distinct-word code exceeds capacity.
For the uniform prior on this code, at each fixed $n$ the density
tends to the log size as $s\to\infty$ on every possible transmitted
pair. The alphabet is finite, so the supremum over finite tilts
and then over lengths gives $G(W)=\log 2$.

\subsection{When the extrema meet}

Suppose $u=v=\tau$. Map each output to
\[
 Z(y)=
 \begin{cases}
 0 & d_*(y)<\tau,\\
 1 & d_*(y)>\tau,\\
 \mathtt{?} & d_*(y)=\tau .
 \end{cases}
\]
A visible symbol equals the input. This induces an asymmetric erasure
channel $E$, with $E(\mathtt{?}\mid a)=e_a=W_a\{d_*=\tau\}$ and
$E(a\mid a)=1-e_a$. Both $e_a$ are positive since the extrema
are attained, and either can equal one. Let
\begin{equation}
 C_E=\max_P I(P,E),\qquad
 I(P,E)=\sum_a P(a)\,D(E_a\wrt PE),\label{eq:CE}
\end{equation}
where $PE$ is the output law and zero-weight rows are omitted.
The maximum exists since $I(P,E)=H(PE)-\sum_aP(a)H(E_a)$ is
continuous on the compact simplex, with $H$ denoting entropy.
We will show $C(W)=G(W)=C_E$.

On any code of common type and any possible $y$ under $x$,
\[
 D_{x,z}(y)=\sum_i(z_i-x_i)(d_*(y_i)-\tau)\le0 .
\]
Each term is nonpositive, with a strict loss exactly at a change
on a visible coordinate. Thus the maximizers are precisely the
words consistent with the visible symbols. For a given mapped output
the visible counts $v_a$ are fixed. Every consistent word has the
same erased counts $r_a$, obtained by subtracting $v_a$ from the
type counts. Its likelihood under $E^n$ is
$\prod_a(1-e_a)^{v_a}e_a^{r_a}$, taking $0^0=1$. This is positive
because the transmitted word is consistent and the output is possible.
All inconsistent words have zero likelihood. Hence the maximizer sets
coincide with those for maximum likelihood (ML) on $E$, including
all ties. The map can erase distinctions in the original observations.
For the related support-based reduction in zero-undetected-error
decoding see \cite[Proposition~II.1 and following discussion]{BLS}
and \cite[Theorems~1 and~3]{CN}.

\subsection{A lower bound at one letter}

The dual offset gives a short proof of achievability in this case.
Fix $P$ on $\{0,1\}$ and use \eqref{eq:offset} with $m=1$ and
\[
 a_s(b)=\log e_b-sb\tau,\qquad b=0,1.
\]
After a common factor is removed, the two tilted scores are
$e_b\exp\{sb(d_*(y)-\tau)\}$. For a possible pair $(b,y)$ with
$P(b)>0$, the ratio in \eqref{eq:offset} tends as $s\to\infty$ to
\[
 \begin{cases}
  1/P(b) & Z(y)=b,\\
  e_b/\sum_jP(j)e_j & Z(y)=\mathtt{?}.
 \end{cases}
\]
On a visible symbol the true score dominates in the limit. At an
erasure the displayed expression holds at every tilt. These ratios
are exactly $E(Z(y)\mid b)/(PE)(Z(y))$. There are finitely many
possible pairs, all with finite limiting log ratios. Lemma~\ref{lem:LM}
gives $G(W)\ge I(P,E)$ by passage to the limit, hence $C(W)\ge G(W)
\ge C_E$.

\subsection{Converse by types}

We give a direct likelihood-ratio argument for the ordinary exponential
converse needed here, a classical result for DMCs \cite{Arimoto}.
The argument will also be useful for a list of possible messages.

\begin{lemma}\label{lem:list}
For a code of size $M\ge1$, let $E$ be a finite channel and $Q$ a
probability distribution on its output alphabet, positive on all possible
outputs. Take $B\ge1$ bounding $|\log(E(z\mid a)/Q(z))|$ on
possible pairs. Suppose every codeword $x$ satisfies
\[
 \sum_{i=1}^n D(E_{x_i}\wrt Q)\le nD_0 .
\]
If the decoder gives weights in $[0,1]$ to messages with sum at most
$N$ at each observation, the mean weight of the sent message satisfies
for any $u>0$
\begin{equation}
 p_{\mathrm{list}}\le \exp\{-nu^2/(2B^2)\}
                      +\frac{N e^{n(D_0+u)}}{M}.
 \label{eq:list}
\end{equation}
\end{lemma}
\begin{proof}
Given $x$, the log likelihood ratio relative to $Q^n$ is a sum of
independent variables with total mean at most $nD_0$. Each summand
has range length at most $2B$ on its support.
Lemma~\ref{lem:bd} bounds the probability of exceeding $n(D_0+u)$
by the first term. Elsewhere replace $E^n(z\mid x)$ in the sum for
mean weight by $e^{n(D_0+u)}Q^n(z)$. Sum first over messages using
the bound $N$ and then over $z$ to get the second term.
\end{proof}

Returning to the mapped channel, fix $R>C_E$ and write
$\delta=(R-C_E)/4$. For $M\ge e^{nR}$ partition the code by type, removing
competitors outside each type. This can only increase success. Within
a type the resulting rule agrees with ML on $E$ with the specified
tie convention, so it has weights as in Lemma~\ref{lem:list} with
$N=1$. For each type with empirical law $P$, use
$Q=(1-\rho)PE+\rho U$, where $U$ is uniform on the three mapped
outputs and $0<\rho<1$ is fixed with $-\log(1-\rho)\le \delta$.
Every word in the type satisfies
\[
 \frac1n\sum_iD(E_{x_i}\wrt Q)
 =\sum_bP(b)D(E_b\wrt Q)
 \le I(P,E)-\log(1-\rho)\le C_E+\delta .
\]
The inequality uses $Q\ge(1-\rho)PE$. The lower bound $Q\ge\rho U$
and the smallest positive entry of $E$ make $B$ uniform over types.
Taking $u=\delta$ in \eqref{eq:list}, a type of size $M_P$ has average success at most
$e^{-n\delta^2/(2B^2)}+e^{n(C_E+2\delta)}/M_P$. Weighting by $M_P/M$ and
summing over at most $n+1$ types gives
\[
 p\le e^{-n\delta^2/(2B^2)}+(n+1)e^{-2n\delta}.
\]
This proves the converse and $C(W)=G(W)=C_E$, including the case
$C_E=0$. Theorem~\ref{thm:main} follows.

This boundary case also fits the earlier multicast method for strict
decoding. In \cite[(36), Theorem~2]{SBmulti}, use the deterministic
mapping to $Z$ above and auxiliary score $\rho(b,z)=\ind_{\{b=z\}}$.
For every supported test law the true letter matches every visible
symbol. A rival with at least the same expected auxiliary score
must agree on all visible symbols almost surely. Hence changes occur
only at $d_*=\tau$. With equal input marginals the mean change in
physical log score is $\tau\,\E(\widetilde X-X)=0$, as required
by (36). This choice gives the threshold $C_E$ before further
minimization. The case $u>v$ is the one that uses strict drift.

\section{A rate between two converse thresholds}\label{sec:comparison}

\subsection{A separation from the multicast bound}

We give a positive-capacity example where Theorem~\ref{thm:main}
certifies exponential decay at a rate below a single-letter converse
threshold. Take binary inputs, three outputs and
\[
 g_0=(0,0,0),\quad g_1=(-1,0,1),\quad q=e^g,\qquad
 W=\begin{pmatrix}0.10&0.80&0.10\\0.44&0.10&0.46\end{pmatrix}.
\]
Here the row difference $d_*=g_1-g_0$ is increasing in the displayed
order. For uniform input $P$, differentiating the one-letter mean
density at zero gives
\[
 \left.\frac{\dd}{\dd s}\E_{PW}\ii_{P,s}^{(1)}\right|_{s=0}
 =\E_{PW}\left[g_X(Y)-\tfrac12(g_0(Y)+g_1(Y))\right]
 =\frac{\E_{W_1}d_*-\E_{W_0}d_*}{4}=\frac1{200}.
\]
The density vanishes at zero, so $G(W)>0$.

Replace the second row by $(0.45,0.10,0.45)$ to form $W^\circ$.
Under either row of $W^\circ$, $d_*(Y)$ has a symmetric law about
zero. For any $x$ sent and fixed rival $z$, $D_{x,z}$ is a sum of
independent symmetric variables. Strict success implies
$D_{x,z}<0$, of probability at most $1/2$. Hence $C(W^\circ)=0$.
Let $U_0=W_0$, $U_1=(0,0.10,0.90)$. Then
\[
 W=\frac{44}{45}W^\circ+\frac{1}{45}U,\qquad
 0<C(W)\le\frac{\log 2}{45}<0.0155
\]
by Theorem~\ref{thm:mix} and $\log 2<0.6975$ (use the first six
terms of the series for $e^{0.6975}$). Thus Theorem~\ref{thm:main}
gives exponential decay at $R=0.03$ nats per use.

For comparison consider Somekh-Baruch \cite[Theorem~2,
(36)--(42)]{SBmulti}, expressing all information quantities in nats
and using the additive score $g$. We show that even the right side of
(41) there is at least $0.0648$. This quantity maximizes over input
laws $P$ the minimum of $I(X;Z)$ under $P J$, where $J$ is a
broadcast channel to $(Y,Z)$ with $Y$ marginal $W$ and the support
condition of (39) there. Specifically, for every test law $A$ on
$(X,Y,Z,\widetilde X)$ satisfying
\[
 A_{XYZ}\ll P J,\qquad A_X=A_{\widetilde X}=P,\qquad
 A_{XZ}=A_{\widetilde X Z},
\]
one must have $\E_A g_X(Y)\le \E_A g_{\widetilde X}(Y)$.
Here $\ll$ means inclusion of supports. The feasible channels in
the exponential statement of that theorem also satisfy this
condition by (40) there, since identical joint laws give identical
auxiliary scores.

Fix $P$ uniform. Whenever $J(y_0,z\mid0)$ and $J(y_1,z\mid1)$ are
both positive, take $A$ with mass $1/2$ at each of
$(0,y_0,z,1)$ and $(1,y_1,z,0)$. Substituting yields
$d_*(y_1)\le d_*(y_0)$. Let $\mathcal H$ collect the $z$ paired under
input~1 with the output of score difference $1$. The two induced
$Z$ rows $Q_a$ satisfy
\[
 Q_1(\mathcal H)\ge0.46,\qquad Q_0(\mathcal H)\le0.10 .
\]
Indeed, under input~0 such a $z$ can occur only with the same
highest output. For $\bar Q=(Q_0+Q_1)/2$, both event probabilities
differ from $\bar Q(\mathcal H)$ by at least $0.18$. Grouping the
terms of relative entropy on $\mathcal H$ and its complement gives
\[
 D(Q_a\wrt\bar Q)\ \ge\
 D\big(\operatorname{Bern}(Q_a(\mathcal H))\wrt
       \operatorname{Bern}(\bar Q(\mathcal H))\big)
 \ \ge\ 2(0.18)^2 .
\]
The first inequality is Jensen's inequality for $u\log u$ within
each group. For fixed second parameter in $(0,1)$ the binary
divergence as a function of the first has second derivative
$1/(u(1-u))\ge4$ and value and derivative zero at equality.
Continuity gives the endpoints. Averaging the two rows yields
$I(X;Z)\ge0.0648$ for every feasible channel at this input.
Minimizing and then maximizing preserves the lower bound.
Thus the indicated single-letter guarantee does not reach $0.03$.
The number $0.0648$ lower-bounds an upper bound on capacity and
carries no achievability implication.

\subsection{How far the comparison goes}

The separation concerns one specific guarantee. In fact a different
auxiliary channel also certifies decay at $0.03$. The distinction
is between ordering the scores at every shared output and ordering
their conditional means. For related conditional comparisons see
\cite[Definition~4]{AGsp} and the binary test in
\cite[Lemma~1, (46)--(49)]{SBgenie}. We give the exponential
argument explicitly.

Use the following joint channel to $(Y,Z)$ independently at each
coordinate, with each triple giving
the joint masses for the three values of $Y$ in thousandths, at the
indicated $Z$.
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{Z=+}&\multicolumn{3}{c}{Z=-}\\
 X=0 & 0&400&100 &100&400&0\\
 X=1 &221&50&329 &219&50&131
\end{array}
\]
Its physical marginal is $W$. For inputs $0,1$ respectively the
conditional means of $d_*$ are $0.20,0.18$ at $+$ and $-0.20,-0.22$
at $-$. Put $r(+)=0.19$, $r(-)=-0.21$. For each $Z^n$ choose a
codeword $w$ maximizing $\sum_i w_i r(Z_i)$, resolving ties in a
fixed order. Conditional on $x,Z^n$ we have, with ordinary Hamming
distance $d_H$,
\[
 \E[D_{x,w}(Y)\mid x,Z^n]
 =\sum_i(w_i-x_i)r(Z_i)+0.01\,d_H(w,x)
 \ge 0.01\,d_H(w,x).
\]
The physical outputs are conditionally independent. Each changed
coordinate contributes a term in $[-1,1]$. At distance $j>0$,
success requires $D_{x,w}\le0$, which has conditional probability
at most $e^{-j/20000}$ by Lemma~\ref{lem:bd}.

For $j<0.001n$ the sent word belongs to a list centered at $w$ of
size at most $(n+1)e^{nH_2(0.001)}$. The auxiliary channel has plus
probabilities $0.50,0.60$. Relative to $Q(+)=0.55$, each row
divergence is at most $1/192$. Indeed the binary divergence has
second derivative at most $25/6$ in its first parameter on
$[0.50,0.60]$, and $\tfrac12(25/6)(0.05)^2=1/192$.
Apply Lemma~\ref{lem:list} to this channel with $B=1$ (the likelihood ratios lie in $[8/9,10/9]$), $D_0=1/192$,
$u=0.01-D_0$ and the list size above. The second term in
\eqref{eq:list} decays exponentially at rate $R=0.03$ since
$H_2(0.001)<0.008$ by $H_2(v)\le v\log(e/v)$ and $\log 1000<7$ (sum $7^j/j!$ through $j=12$).
Together with the bound for $j\ge0.001n$ this proves the assertion
under either tie rule. This calculation uses a particular splitting
of the physical channel. Theorem~\ref{thm:main} needs no such split
to reach every fixed rate above capacity.

\clearpage
\section{Growing tilts and a limit in probability}\label{sec:tilts}

\subsection{The comparison in equation (80)}

In arXiv:2612.27539v1, Molina, Moeini and Guillén i Fàbregas
\cite[Theorem~2, (59)]{MMG} optimize an information-spectrum expression over sequences of input
laws and nonnegative real tilts $s_n$. In the product setting,
condition (79) in that version requires the single-letter metric to
be strictly positive on the channel support. With
$Z_n=n^{-1}\ii_{P_n,s_n}^{(n)}(X,Y)$, equation (80) there asserts
the comparison
\begin{equation}
  \mathop{\mathrm{p}\text{-}\liminf}_{n\to\infty} Z_n
       \ \le\ \liminf_{n\to\infty}\E Z_n .
 \label{eq:target}
\end{equation}
The left side is the supremum of $a$ such that
$\p\{Z_n\le a\}\to0$. Appendix~A of \cite{MMG} gives this comparison
under uniform integrability. The issue is whether the hypotheses
leading to (80) provide that control for unrestricted tilt sequences.

\begin{example}[A negative tail at growing tilt]\label{ex:tilt}
Use the binary symmetric channel of crossover probability $1/4$ and
the positive metric $q(x,y)=1$ for a match and $1/2$ otherwise.
Let $P_n$ be uniform on $0^n,1^n$ and put $s_n=8^n$.
With $J$ the number of flips, $J\sim\operatorname{Bin}(n,1/4)$ and
\[
 Z_n=\frac{\log 2-
         \log\big(1+\exp\{s_n(2J-n)\log 2\}\big)}{n}.
\]
Indeed the rival matches exactly the flipped positions. With
probability tending to one, $J<n/2$, by the law of large numbers.
On this event $0\le Z_n\le(\log 2)/n$, so $Z_n\to0$ in probability
and the left side of \eqref{eq:target} is zero. Everywhere
$Z_n\le(\log 2)/n$. On $J=n$, of probability $4^{-n}$, the
upper bound improves to $(\log 2)/n-s_n\log 2$. Hence
\[
 \E Z_n\le\frac{\log 2}{n}-4^{-n}8^n\log 2
          =\frac{\log 2}{n}-2^n\log 2\longrightarrow-\infty.
\]
Thus even an everywhere positive metric bounded by one does not
ensure \eqref{eq:target} for arbitrary $s_n$.
\end{example}

\subsection{The same failure at the optimal spectral rate}

One might hope to exclude the example because two words have zero
limiting rate. In fact the problem persists at capacity on the same
channel. Write $C$ for its mismatch capacity. It is positive. For
uniform input and $s=\log 3/\log 2$, the powered metric is proportional
to the channel law, so the one-letter mean density is
$\log 2-H_2(1/4)>0$.

Take reliable codes under the strict rule with $R_n=(\log M_n)/n\to C$.
For instance, use positive rates $r_k\uparrow C$ from below and increasing
cutoffs $n_k\to\infty$ after which rate $r_k$ and error at most
$1/k$ are available. Use one word for $n<n_1$. On $[n_k,n_{k+1})$ keep the
$\lceil e^{nr_k}\rceil$ words of smallest individual error. Their
average error cannot increase upon restriction. Use the uniform
prior on each resulting code and again take $s_n=8^n$.

Whenever decoding is strictly correct, every rival loses by at
least $\log 2$ in total log score, since Hamming distances are
integers. In particular these tilts even belong to the sets
$\mathcal S_n$ used in \cite[Corollary~1.2, (48)--(52)]{MMG}
for all large $n$. The maximum rival log ratio on strict decoding
regions is at most $-\log 2$, so adding $s_n$ times that maximum
to $\log M_n$ gives at most $(n-8^n)\log 2\le0$.
Thus on an event of probability tending to one,
\[
 R_n-\frac1n\log\big(1+2^n 2^{-s_n}\big)
 \le Z_n\le R_n.
\]
Consequently $Z_n\to C$ in probability.

No spectral
limit inferior for this channel and metric can exceed $C$. Indeed
for any positive rate $r$ below such a limit, draw $\lceil e^{nr}\rceil$
words independently from the corresponding $P_n$ at that length.
Write $\widetilde Z_n$ for the normalized density of this candidate sequence.
The Markov and union bounds of Lemma~\ref{lem:achieve} now give
average strict error at most
\[
 \p\{\widetilde Z_n<n^{-1}\log\lceil e^{nr}\rceil+\epsilon\}+e^{-n\epsilon}
\]
in expectation. Here $\epsilon>0$ makes
$r+2\epsilon$ smaller than the spectral limit inferior. This bound
vanishes by definition, and removing duplicate words as before yields
every smaller rate. This proves optimality for the spectral objective
without using a general capacity formula.

On the event of all flips, every different word beats the sent one
by at least $\log 2$ in log score, and $M_n\ge2$ eventually. Since
$Z_n\le R_n$ everywhere,
\[
 \E Z_n\le R_n-4^{-n}\frac{8^n\log 2}{n}
       \longrightarrow-\infty .
\]
Even optimality for the spectral objective therefore fails to ensure
the comparison for the very same sequence.

\subsection{What the examples decide}

For $q>0$ and $s_n\le s_*$, comparison with the extreme products
gives $|Z_n|\le s_*\log(\max q/\min q)$. Lemma~2 of \cite{MG}
concerns a fixed product score under stochastic decoding. A bound
for a fixed score supplies no uniform control over its growing powers.

The examples invalidate the unrestricted step from (79) to (80)
used to obtain (85) in the proof of \cite[Theorem~3]{MMG}. They leave
open the possibility of choosing a different sequence after
optimization. In particular they refute neither the optimized inequality
(85) nor the capacity statements (82)--(84). On the example itself,
Theorem~\ref{thm:main} proves the equality. Our converse uses the
finite expectation in \eqref{eq:sum} at a tilt fixed after the rate
gap and the channel decomposition. All infinite-tilt limits in
Section~\ref{sec:binary} are at fixed block length on finite supports
with finite limiting log ratios.

A separate feasibility issue occurs in an earlier preprint.
Somekh-Baruch \cite[Theorems~8 and~9]{SBgeneral} states a
bounded-score formula and a separate spectral strong converse
criterion. In Appendix~A, Step~9 of that version, the minimization
in (194) is described as nonempty. Consider a binary erasure channel
with erasure probability $0<e<1$ and additive score
$\ind_{\{x=y\}}$ on each coordinate. For any input law the true
mean normalized score is $1-e$ and the average row maximum is one.
The required output marginal forces an expected fraction $e$ of
erasures, so every coupling has mean score at most $1-e$. The
requirement in (194) of at least $\min(1-e+\delta,1)$ is infeasible
for every $\delta>0$. This observation is confined to that step of
the cited preprint. The formula holds in this example by applying
the binary result to the exponential of the score.

\section{Scope}

The positive-metric result gives a threshold in terms of block
optimizations, without a rate of convergence for those optimizations
or a claim of an optimal success exponent. For larger input alphabets
with sparse supports, a replacement row that creates drift can assign
mass to an impossible output. In that event subtracting a positive
multiple of the row need not leave a channel. Also, on a sparse
channel a zero metric entry may be impossible for the transmitted
letter while still affecting a rival's score. The safe-input reduction
does not resolve that situation. The arguments here leave the
general sparse-channel strong converse undecided.

\clearpage
\phantomsection
\section*{AI disclosure}
\addcontentsline{toc}{section}{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\phantomsection
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{2.6pt plus 1pt}
\setlength{\parskip}{0pt}
\interlinepenalty=10000

\bibitem{Arimoto}
S.~Arimoto.
\href{https://doi.org/10.1109/TIT.1973.1055007}{On the converse to the coding theorem for discrete memoryless channels}.
\tit\ \textbf{19}(3), 357--359 (1973).

\bibitem{AG}
E.~Asadi Kangarshahi and A.~Guillén i Fàbregas.
\href{https://doi.org/10.1109/TIT.2021.3058070}{A single-letter upper bound to the mismatch capacity}.
\tit\ \textbf{67}(4), 2013--2033 (2021).

\bibitem{AGsp}
E.~Asadi Kangarshahi and A.~Guillén i Fàbregas.
A sphere-packing error exponent for mismatched decoding.
\arxivlink{2111.04797v2} (2022).

\bibitem{BLS}
C.~Bunte, A.~Lapidoth and A.~Samorodnitsky.
The zero-undetected-error capacity approaches the Sperner capacity.
\arxivlink{1309.4930v2} (2014).

\bibitem{CN}
I.~Csiszár and P.~Narayan.
\href{https://user.eng.umd.edu/~prakash/papers/Csiszar_Narayan-IT_1995.pdf}{Channel capacity for a given decoding metric}.
\tit\ \textbf{41}(1), 35--43 (1995).

\bibitem{GLT}
A.~Ganti, A.~Lapidoth and İ.~E.~Telatar.
\href{https://www.isiweb.ee.ethz.ch/papers/arch/alap-2000-3.pdf}{Mismatched decoding revisited: General alphabets, channels with memory, and the wide-band limit}.
\tit\ \textbf{46}(7), 2315--2328 (2000).

\bibitem{McD}
C.~McDiarmid.
\href{https://doi.org/10.1017/CBO9781107359949.008}{On the method of bounded differences}.
In J.~Siemons (ed.), \emph{Surveys in Combinatorics, 1989},
Cambridge University Press, 148--188 (1989).

\bibitem{Mergen}
G.~Mergen.
\href{https://www.gokhanmergen.com/agentic-information-theory/papers/mismatched-capacity-multiletter-lm.html}{Mismatch capacity equals the multi-letter LM rate for full-support and binary-input channels}.
Agentic Information Theory, preprint announcement, 13 December 2026.
Also listed as \href{https://www.gokhanmergen.com/agentic-information-theory/papers/index.html}{Mismatch capacity and the multi-letter LM rate: Full-support and binary-input channels}.

\bibitem{MG}
F.~Molina and A.~Guillén i Fàbregas.
Mismatch capacity under stochastic decoding.
\arxivlink{2604.17964v2} (2026).

\bibitem{MMG}
F.~Molina, S.~A.~Moeini and A.~Guillén i Fàbregas.
Mismatch capacity revisited: General formula and the Csiszár-Narayan conjecture.
\arxivlink{2612.27539v1} (16 December 2026).

\bibitem{Scarlett}
J.~Scarlett.
Diagnosing the refuted mismatched decoding converse for binary-input channels.
\arxivlink{2609.28109v1} (2026).

\bibitem{survey}
J.~Scarlett, A.~Guillén i Fàbregas, A.~Somekh-Baruch and A.~Martinez.
Information-theoretic foundations of mismatched decoding.
\arxivlink{2003.11694v5} (2020, revised 2026).

\bibitem{SSMG}
J.~Scarlett, A.~Somekh-Baruch, A.~Martinez and A.~Guillén i Fàbregas.
A counter-example to the mismatched decoding converse for binary-input
discrete memoryless channels. \arxivlink{1508.02374v1} (2015).

\bibitem{SBgeneral}
A.~Somekh-Baruch.
A general formula for the mismatch capacity.
\arxivlink{1309.7964v1} (2013).

\bibitem{SBmargin}
A.~Somekh-Baruch.
Converse theorems for the DMC with mismatched decoding.
\arxivlink{1805.10695v1} (2018).

\bibitem{SBmulti}
A.~Somekh-Baruch.
A single-letter upper bound on the mismatch capacity via multicast transmission.
\arxivlink{2007.14322v2} (2021).

\bibitem{SBgenie}
A.~Somekh-Baruch.
Upper bounds on the mismatched reliability function and capacity using a genie receiver.
\arxivlink{2203.08524v3} (2022).
\end{thebibliography}
\endgroup
\end{document}